\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Htwo}{H^2}
\newcommand{\nnorm}[1]{\left\lVert #1\right\rVert}

\hypersetup{pdftitle={The cost of time invariance in private continual counting},
            pdfauthor={},pdfsubject={Continual observation under differential privacy}}

\title{The cost of time invariance in private continual counting}
\author{}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Jacobsen and Fawaz ask whether an infinite lower triangular Toeplitz
factorization of the prefix matrix can have bounded column sensitivity
and Gaussian variance \(O(\log^2 t)\). We prove that the normalized
variance divided by \(\log^2 t\) tends to infinity and establish a
stronger summability obstruction. It rules out the critical
\(\log^2 t\log\log t\) variance bound and extends to any fixed number of
iterated logarithms. With a finite cap \(N\), the optimal normalized
standard deviation divided by \(\log(t+1)\), maximized over \(t\le N\),
is asymptotic to \(\sqrt{\log\log N}/(\sqrt 2\pi)\).
An independent construction with time-dependent coefficients attains
the finite-horizon leading constant \(1/\pi\) without knowing the
stopping time. The obstruction also applies when a time-invariant
Gaussian mechanism uses multiple independent noise channels.
\end{abstract}

\section{Model and statements}

A private continual counter estimates the running total as each record
arrives. A time-invariant Gaussian implementation can use a causal
convolution, so a single sequence of coefficients specifies the noise for
every release. When the stream length is unknown, this restriction
forces an accuracy cost. We quantify that cost both over unbounded
streams and when a cap \(N\) is given but a single convolution must
serve all release times through \(N\). The finite-cap objective compares
the noise with the logarithmic error scale at each release.

The lower bound separates contributions from different time scales
by applying differences of moving averages to a Toeplitz factorization.
A weighted frequency argument gives the exact finite-cap coefficient.
The time-dependent construction retains the leading precision of the
known-horizon Gaussian mechanism. The resource cost of computing
online convolutions has also been studied through lower bounds on
memory \cite{AY}.

Write \(P_n=(\boldsymbol{1}_{i\ge j})_{i,j=1}^n\).
For a prefix count at time \(t\), every event changes a single stream
coordinate by at most one. Privacy is required for every finite
transcript under \(\rho\)-zero-concentrated differential privacy
(\(\rho\)-zCDP) \cite{BS}. Its adjacency convention covers binary streams.
To express the Toeplitz restriction, let \(L(z)=\sum_{j\ge0}l_jz^j\)
and \(R(z)=\sum_{j\ge0}r_jz^j\) denote formal power series with real
coefficients. Their finite lower triangular Toeplitz sections are
denoted \(L_{[n]}\) and \(R_{[n]}\).
The equation \(L_{[n]}R_{[n]}=P_n\) is equivalent to
\(L(z)R(z)=(1-z)^{-1}\pmod {z^n}\).
Set
\[
 V_t=\sum_{j<t}|l_j|^2=\nnorm{L_{[t]}}_{2\to\infty}^2,\qquad
 B_N=\sum_{j<N}|r_j|^2=\nnorm{R_{[N]}}_{1\to2}^2 .
\]
If \(N=\infty\), bounded sensitivity means \(B_\infty<\infty\).
The resulting Gaussian mechanism adds noise with covariance
\(B_N L_{[t]}L_{[t]}^\mathsf{T}/(2\rho)\) to the true prefix vector
through time \(t\). Its marginal variance at time \(t\) is
\(B_N V_t/(2\rho)\). The scalar noise scale follows by applying
\(L_{[t]}^{-1}\) and observing that the whitened workload is \(R_{[t]}\).

The lower triangular square-root factorization \cite{FHU} gives leading
constant \(1/\pi\) for the normalized maximum marginal standard
deviation when the horizon is known \cite{HUU}. For an unknown horizon,
Jacobsen and Fawaz give an infinite Toeplitz mechanism with variance
\(O_\eta((\log^2 t)(\log\log t)^{1+\eta})\) for every \(\eta>0\).
They ask in \cite[Section~6, Open Question~1]{JF} whether bounded
sensitivity can coexist with \(V_t=\Theta(\log^2 t)\).

\begin{theorem}\label{thm:sum}
Let \(m_k=2^{2^k}\) for \(k\ge0\). For any finite or infinite
Toeplitz factorization of the prefix workload through horizon \(N\)
as above, an absolute constant \(C\) satisfies
\[
 \sum_{\substack{k\ge4\\m_{k+1}\le N}}
     \frac{4^k}{V_{m_{k+1}}}\ \le\ C B_N.
 \tag{1}
\]
For \(N=\infty\) and \(B_\infty<\infty\), one also has
\[
 \lim_{t\to\infty}\frac{\sqrt{V_t}}{\log t}=+\infty .
 \tag{2}
\]
\end{theorem}

\begin{corollary}\label{cor:channels}
The lower bounds extend to noise generated by a time-invariant causal
convolution with any number of independent, unit-variance Gaussian
channels started at time \(1\). At finite horizon \(N\), the optimal
normalized standard deviation divided by \(\log(t+1)\), maximized
over \(t\le N\), has the same leading asymptotic in this larger class.
\end{corollary}

\begin{corollary}\label{cor:iterates}
For any fixed \(J\ge2\), bounded sensitivity rules out an upper bound
\[
 V_t=O\!\left((\log t)^2\prod_{j=2}^{J}\log^{(j)}t\right),
 \tag{3}
\]
where \(\log^{(j)}\) denotes the \(j\)-fold natural logarithm, evaluated
for sufficiently large \(t\). For every \(\eta>0\), there is such a
factorization with the last logarithm in (3) raised to \(1+\eta\).
\end{corollary}

\begin{theorem}\label{thm:cap}
Define
\[
 K_N=\inf_{\substack{L_{[N]},R_{[N]}\ \mathrm{Toeplitz}\\
                     L_{[N]}R_{[N]}=P_N}}
       \sqrt{B_N}\max_{1\le t\le N}\frac{\sqrt{V_t}}{\log(t+1)},
 \tag{4}
\]
where the factors in (4) are lower triangular. Then
\[
 K_N^2\ \sim\ \frac{\log\log N}{2\pi^2}\qquad(N\to\infty).
\]
For all \(N\ge1\), \(K_N=\Theta(\sqrt{1+\log(1+\log N)})\).
\end{theorem}

\section{A lower bound from differences of averaging filters}

The factorization norm \(\gamma_2(A)\) is the infimum, over \(A=BC\),
of the maximum Euclidean row norm of \(B\) times the maximum
Euclidean column norm of \(C\). Restriction to a submatrix is
contractive. The triangle inequality follows by taking direct sums
of factor vectors after rescaling each pair of factors to balance
its two maxima.

\begin{lemma}\label{lem:prefix}
For \(n\ge1\), one has \(\gamma_2(P_n)\ge \pi^{-1}\log(n+1)\).
\end{lemma}

\begin{proof}
For an \(n\)-by-\(n\) matrix \(A=BC\), the trace norm satisfies
\(\nnorm{A}_*\le\nnorm{B}_{\mathrm F}\nnorm{C}_{\mathrm F}\).
Consequently \(\gamma_2(P_n)\ge\nnorm{P_n}_*/n\).
The inverse of \(P_n\) is \(D=I-S_n\), where \(S_n\) is the lower shift.
The eigenvectors of \(D^\mathsf{T}D\) have coordinates
\(\sin(j\phi)\) for \(1\le j\le n\), with boundary conditions
\(u_0=0\) and \(u_{n+1}=u_n\).
Thus the singular values of \(P_n\) are
\(\bigl(2\sin((2i-1)\pi/(4n+2))\bigr)^{-1}\) for \(1\le i\le n\).
Using \(\sin x\le x\) and \(1/(2i-1)\ge1/(2i)\) gives the result.
\end{proof}

Define \(A_m(z)=m^{-1}\sum_{j=0}^{m-1}z^j\). For any polynomial \(F\),
let \(F_{[n]}=F(S_n)\). Take the coefficients of \(R\) below \(N\)
as \(R^{(N)}\) if \(N<\infty\), and take \(R^{(N)}=R\) if \(N=\infty\).
In the latter case we assume \(B_\infty<\infty\), so this series
belongs to \(\Htwo\). We use the \(\Htwo\) norm given by the Euclidean
norm of the Taylor coefficient vector.

\begin{lemma}\label{lem:filter}
For \(1\le m\le n\le N\),
\[
 \begin{split}
 \sqrt{V_n}\,\nnorm{R^{(N)}A_m}_{\Htwo}
    &\ \ge\ \frac{1}{\pi}\log(\lfloor n/m\rfloor+1),\\
 \sqrt{V_n}\,\nnorm{R^{(N)}(A_m-A_n)}_{\Htwo}
    &\ \ge\ \frac{1}{\pi}\log(\lfloor n/m\rfloor+1)-1.
 \end{split}
 \tag{5}
\]
\end{lemma}

\begin{proof}
The product \(P_n(A_m)_{[n]}\) has coefficient
\(\min\{d+1,m\}/m\) on its lower diagonal of lag \(d\).
In rows \(im\) and columns \(1+(j-1)m\), for
\(1\le i,j\le\lfloor n/m\rfloor\), it is exactly
\(P_{\lfloor n/m\rfloor}\). Also \(P_n(A_n)_{[n]}=P_n^2/n\),
which has factorization norm at most 1 by taking both factors to be
\(P_n/\sqrt n\).
For either \(F=A_m\) or \(F=A_m-A_n\), the first \(n\) coefficients
of \(R^{(N)}F\) define the right factor in
\[
 P_n F_{[n]}=L_{[n]}(R^{(N)}F)_{[n]}.
\]
Its maximum column norm is at most \(\nnorm{R^{(N)}F}_{\Htwo}\).
The submatrix bound and the triangle inequality give (5).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sum}]
Let \(F_k=A_{m_k}-A_{m_{k+1}}\).
For \(0<a=|\theta|\le\pi\), the finite geometric series and the
triangle inequality yield
\[
 |A_m(e^{i\theta})|\le \min\{1,\pi/(ma)\},\qquad
 |1-A_m(e^{i\theta})|\le (m-1)a/2.
\]
For the indices \(m_{k+1}a\le1\) we have \(|F_k|\le m_{k+1}a\).
For \(m_ka\ge1\), we have \(|F_k|\le 2\pi/(m_ka)\).
Each of these two sets of squared bounds is summable uniformly in
\(\theta\) because the successive \(m_k\) have ratio at least 2.
At most one index lies between the two sets, and \(|F_k|\le 2\)
there. At \(\theta=0\) all differences vanish. Hence
\[
 \sup_{\theta\in[-\pi,\pi]}\sum_{k\ge0}|F_k(e^{i\theta})|^2
     \ \le\ \frac43+\frac{16\pi^2}3+4.
\]
Parseval and monotone convergence give
\(\sum_k\nnorm{R^{(N)}F_k}_{\Htwo}^2\le C_0B_N\).
Now apply (5) with \(m=m_k\), \(n=m_{k+1}=m_k^2\). For
\(k\ge4\) the right hand side of the second bound is at least
\(2^{k-1}\log(2)/\pi\). Squaring, dividing by \(V_{m_{k+1}}\),
and summing proves (1).

For (2), set \(m=\lfloor\sqrt n\rfloor\) in the first bound of (5).
For \(R\in\Htwo\), the products \(R A_m\) tend to zero in \(\Htwo\).
Indeed, the circle multipliers \(A_m\) have modulus at most 1,
and converge pointwise to zero off \(\theta=0\). Apply dominated
convergence to \(|R(e^{i\theta})|^2|A_m(e^{i\theta})|^2\).
The lower bound in (5) divided by \(\log n\) tends to
\(1/(2\pi)\), proving (2).
\end{proof}

At \(n=m_{k+1}\), the bound in (3) divided by \(4^k\) is
\[
 O\!\left(k\prod_{j=1}^{J-2}\log^{(j)}k\right).
\]
Taking reciprocals would make the series in (1) diverge by the
integral test. This proves the lower bound in Corollary~\ref{cor:iterates}.
For Theorem~\ref{thm:cap}, fix a factorization and let \(K\) be its
value in (4). Since \(V_t\le K^2\log^2(t+1)/B_N\), every summand
in (1) is at least \(c B_N/K^2\). The number of eligible indices is
\(\log_2\log_2 N+O(1)\) as \(N\to\infty\). The term \(t=1\)
also gives \(K\ge1/\log 2\), so the claim follows for the lower bound.

\begin{proof}[Proof of the lower bounds in Corollary~\ref{cor:channels}]
For a real separable Hilbert space \(\mathcal H\), regard the filter
\(l_j\) as a vector of channel coefficients in \(\mathcal H\).
Write \(L_{[n]}:\mathcal H^n\to\mathbb R^n\) for the causal
convolution with these coefficients. With independent isonormal
Gaussian noise on the \(n\) inputs, its output has covariance
\(\Sigma_n=L_{[n]}L_{[n]}^\mathsf{T}\) and marginal variance
\(V_t=\sum_{j<t}\nnorm{l_j}_{\mathcal H}^2\).
Here \(L_{[n]}^\mathsf{T}\) is the Hilbert-space adjoint.
Finite privacy and the spanning set of neighboring
output differences \(P_ne_i\) imply that \(\Sigma_n\) is invertible.
The first-event privacy constraint gives
\(\nnorm{\Sigma_n^{-1/2}\boldsymbol{1}_n}_2^2\le2\rho\).
The latent sequence \(r^{[n]}=L_{[n]}^\mathsf{T}\Sigma_n^{-1}
\boldsymbol{1}_n\) solves \(L_{[n]}r^{[n]}=\boldsymbol{1}_n\)
with squared norm at most \(2\rho\).
Shifting this sequence and truncating at the right boundary gives
the columns of a time-invariant right factor through horizon \(n\).
For an infinite horizon, pad the sequences with zeros and take a
weakly convergent subsequence in \(\ell^2(\mathbb N;\mathcal H)\).
Each output condition is a fixed continuous linear functional, so
the limit \(r\) solves the first-column identity at all times.
Its squared norm is at most \(2\rho\).
The shifted copies of \(r\) give the infinite right factor.

The proof of Theorem~\ref{thm:sum} then uses vector-valued \(R\) and
row-valued \(L\). Extraction in Lemma~\ref{lem:filter} is unchanged,
since the factorization uses vectors in Hilbert space, whose
finite-dimensional span suffices for \(\gamma_2\). Parseval applies
with \(\nnorm{R(e^{i\theta})}_{\mathcal H}^2\) in the integral.
The finite and infinite conclusions follow from \(B_N\le2\rho\).
At \(t=1\), privacy also implies \(\sqrt{2\rho V_1}\ge1\),
giving the finite lower bound for small caps.
\end{proof}

\section{Logarithmic factors give matching upper bounds}

We use elementary radial estimates for a variant of the logarithmic
perturbation of Jacobsen and Fawaz \cite[Section~3.3]{JF}.
Use the principal complex logarithm and define
\[
 H_1(z)=2-\log(1-z),\qquad H_{j+1}(z)=1+\log H_j(z).
\]
These are analytic for \(|z|<1\) and have real part bounded below by 1.
With fixed positive exponents \(\beta_j\) let
\[
  G(z)=\prod_{j=1}^J H_j(z)^{\beta_j},\qquad
  L(z)=(1-z)^{-1/2}G(z)^{1/2},\qquad
  R(z)=(1-z)^{-1/2}G(z)^{-1/2}.
\]
Powers and square roots here use the analytic logarithms of the
individual factors and their sum for \(\log G\). The coefficients are
real and \(LR=(1-z)^{-1}\).

If \(r\in[1/2,1)\) and \(|\theta|\le\pi\), put \(u=1-r+|\theta|\).
Then \(|1-re^{i\theta}|\asymp u\), with absolute constants, by the
identity \(|1-re^{i\theta}|^2=(1-r)^2+4r\sin^2(\theta/2)\).
Set \(h_1(u)=2+\log^+(1/u)\) and \(h_{j+1}=1+\log h_j\).
Since the real part of \(-\log(1-z)\) is \(-\log|1-z|\) and its
imaginary part is bounded, \(|H_1(re^{i\theta})|\asymp h_1(u)\).
The same estimate holds for each later \(H_j\) by induction from
\(\Re(1+\log H_j)=1+\log|H_j|\), using \(\Re H_j\ge1\).
Denote \(g(u)=\prod h_j(u)^{\beta_j}\). Parseval on the
circle of radius \(r\) bounds the squared radial norms of \(L,R\)
by constants times, respectively,
\[
 \int_{1-r}^{1+\pi}\frac{g(u)}u\,du,\qquad
 \int_{1-r}^{1+\pi}\frac{1}{u g(u)}\,du.
 \tag{6}
\]
At \(r=1-1/n\), \(n\ge2\), a squared radial norm bounds the sum
of the first \(n\) coefficient squares up to an absolute factor
because \(r^{2(n-1)}\) is bounded below. When \(J\ge2\) with
\(\beta_1=\cdots=\beta_{J-1}=1\), \(\beta_J=1+\eta\), the
right integral in (6) converges down to zero by successive logarithm
substitutions. Monotone convergence on coefficients proves
\(B_\infty<\infty\). The left integral in (6) is
\(O(g(1/n)\log n)\) because \(g\) is nonincreasing. This gives
the upper bound of Corollary~\ref{cor:iterates}.
With \(J=1,\beta_1=1\), the integrals give instead
\(V_t=O(\log^2(t+1))\) and
\(B_N=O(1+\log(1+\log N))\). At finite \(N\), truncate these
factors at degree \(N-1\). This settles the upper bound of
Theorem~\ref{thm:cap} and Corollary~\ref{cor:channels} up to
multiplicative constants.

\section{The leading constant with a finite cap}

Write \(d\mu(\theta)=d\theta/(2\pi)\) and
denote the Poisson kernel by \(P_r^{\mathrm{Pois}}(a)\).
We first bound the effect of sampling an analytic function on a
curve that approaches the unit circle near frequency zero.

\begin{lemma}\label{lem:poisson}
Fix \(\xi>0\) and put \(f(\theta)=|\theta|^{1+\xi}\).
For sufficiently small \(h>0\), every \(d\in[0,f(h)/2]\) and
every analytic polynomial \(G\) obey
\[
 \int_{|\theta|\le h}
   \bigl\|G\bigl((1-w(\theta))e^{i\theta}\bigr)\bigr\|^2\,d\mu(\theta)
 \le \Lambda(h)\int_{-\pi}^{\pi}\|G(e^{i\theta})\|^2\,d\mu(\theta),
 \quad
 w(\theta)=\frac{\max\{f(\theta)-d,f(\theta)/2\}}{1-d},
 \tag{7}
\]
where \(\Lambda(h)=1+O_\xi(h^{\xi/2})\) is independent of \(G,d\).
The inequality also holds for polynomials with Hilbert-space values.
\end{lemma}

\begin{proof}
By the Poisson formula and Jensen's inequality for squared norms,
the required bound is
\[
 \sup_{\phi\in[-\pi,\pi]}\int_{|\theta|\le h}
    P_{1-w(\theta)}^{\mathrm{Pois}}(\theta-\phi)\,d\mu(\theta)
 \le 1+O_\xi(h^{\xi/2}).
\]
On \(|\theta|\le2h\), \(w(\theta)\asymp|\theta|^{1+\xi}\) and its
piecewise derivative is \(O_\xi(|\theta|^\xi)\), uniformly in \(d\).
If \(|\phi|\ge2h\), the circular distance is at least \(|\phi|/2\)
and the integral is \(O_\xi(h^\xi)\). If \(\phi=0\), the kernel
is \(O_\xi(|\theta|^{\xi-1})\), with the same integral bound.
Otherwise put \(v=|\phi|<2h\) and \(a=h^{\xi/2}\).
On \(|\theta-\phi|\le av\), one has
\(w(\theta)=w(\phi)(1+O_\xi(a))\).
The Poisson kernel formula
\[
 P_{1-s}^{\mathrm{Pois}}(\theta-\phi)
   =\frac{2s-s^2}{s^2+4(1-s)\sin^2((\theta-\phi)/2)}
\]
then gives a relative factor \(1+O_\xi(a)\) compared to the
kernel with \(s=w(\phi)\). The latter integrates to 1 over
the full circle. On the region \(|\theta|\le 4v\) with
\(|\theta-\phi|>av\), the kernel is
\(O_\xi(v^{1+\xi}/|\theta-\phi|^2)\),
yielding \(O_\xi(h^\xi/a)\) upon integration.
On the remaining region \(|\theta|>4v\), it is
\(O_\xi(|\theta|^{\xi-1})\).
Adding these estimates proves (7). The point \(\theta=0\) may
be omitted from the integral.
\end{proof}

\begin{proof}[Sharp lower bound in Theorem~\ref{thm:cap}]
Normalize \(B_N=1\). Let \(K\) be the value in (4) for a pair
of factors within \(1/N\) of the infimum, so
\(K=O(\sqrt{\log\log N})\) by the preceding bound. Use the Taylor
polynomials of the factors through degree \(N-1\), denoted \(L,R\).
For \(|z|\le1-N^{-1/2}\) their product satisfies
\[
 \left|L(z)R(z)-\frac1{1-z}\right|
 \le (1+K\log(N+1))\sqrt N\,e^{-\sqrt N}=o(1).
 \tag{8}
\]
The coefficients below degree \(N\) agree exactly. Each product
coefficient in the tail is bounded by
\(\sqrt{V_NB_N}\le K\log(N+1)\) by Cauchy--Schwarz, proving (8).

For fixed \(\xi>0\) and small \(h\), put \(s_0=\log(1/h)\)
and \(S=\log N/(2(1+\xi))\). On the arc
\(E=\{\theta:e^{-S}\le|\theta|\le h\}\), let
\(s=\log(1/|\theta|)\) and \(z_\theta=(1-f(\theta))e^{i\theta}\).
The cap in (8) holds on \(E\), and
\(|1-z_\theta|\le(1+h^\xi)|\theta|\).
Thus
\[
 J=\int_E \frac{|L(z_\theta)R(z_\theta)|}{s}\,d\mu(\theta)
 \ \ge\ \frac{\log S}{\pi(1+h^\xi)}-O_{\xi,h}(1).
 \tag{9}
\]
By Lemma~\ref{lem:poisson} with \(d=0\),
\(\int_E |R(z_\theta)|^2\,d\mu(\theta)\le\Lambda(h)\).

For \(u\in[s_0,S]\) define
\[
 b(u)=\int_{e^{-u}\le|\theta|\le h}|L(z_\theta)|^2\,d\mu(\theta).
\]
Take \(d=e^{-(1+\xi)u}/2\) and \(q=1-d\).
On the integration region, \(f(\theta)\ge2d\), so
\(1-w(\theta)=(1-f(\theta))/q\) in (7).
Apply (7) to \(G(z)=L(qz)\). Parseval then gives
\[
 b(u)\le\Lambda(h)\sum_{j<N}|l_j|^2q^{2j}
 \ \le\ \Lambda(h)K^2\bigl((1+\xi)u+C\bigr)^2
 \tag{10}
\]
with an absolute constant \(C\). For the last step, extend \(V_n\)
by \(V_N\) after \(n=N\). The coefficient sum equals
\((1-q^2)\sum_{n\ge1}V_nq^{2(n-1)}\). Use
\(V_n\le K^2\log^2(n+1)\) and Jensen on the concave function
\(\log^2(n+e)\) with geometric mean \(1/(1-q^2)\).
Since \(1-q^2\ge d\), this gives (10).

Integrating by parts, using \(b(s_0)=0\), now shows
\[
 \int_E \frac{|L(z_\theta)|^2}{s^2}\,d\mu(\theta)
 =\frac{b(S)}{S^2}+2\int_{s_0}^S\frac{b(u)}{u^3}\,du
 \le 2\Lambda(h)K^2(1+\xi)^2\log S+O_{\xi,h}(K^2).
\]
Apply Cauchy--Schwarz to the left hand side of (9) and the
unweighted integral for \(R\). As \(\log S\sim\log\log N\), it gives
\[
 \liminf_{N\to\infty}\frac{K_N^2}{\log\log N}
 \ge \frac{1}{2\pi^2(1+\xi)^2(1+h^\xi)^2\Lambda(h)^2}.
\]
Let \(h\) decrease to zero and then let \(\xi\) decrease to zero.
For Hilbert-valued coefficient vectors, the product in (8) is the
bilinear pairing of the two polynomials. Its modulus is at most
the product of their norms, the tail estimate uses the same
Cauchy--Schwarz inequality, and (7) holds as stated. Thus the
same lower constant applies to Corollary~\ref{cor:channels}.
\end{proof}

\begin{proof}[Sharp upper bound in Theorem~\ref{thm:cap}]
Take \(L_0=(1-z)^{-1/2}H_1^{1/2}\),
\(R_0=(1-z)^{-1/2}H_1^{-1/2}\) as in Section~3.
We need the leading coefficients of the radial squared norms.
For any fixed \(\lambda\ge0\), let \(R_\lambda=R_0 e^{\lambda(1-z)}\).
For \(\delta=1-r\downarrow0\), the required two upper estimates are
\[
 \begin{split}
 \limsup_{\delta\downarrow0}
   \frac{\int|L_0(re^{i\theta})|^2\,d\mu(\theta)}
        {\log^2(1/\delta)}&\le\frac1{2\pi},\\
 \limsup_{\delta\downarrow0}
   \frac{\int|R_\lambda(re^{i\theta})|^2\,d\mu(\theta)}
        {\log\log(1/\delta)}&\le\frac1{\pi}.
 \end{split}
 \tag{11}
\]
Indeed, on \(\delta\le|\theta|\le h\), the modulus of
\(1-re^{i\theta}\) lies between
\(\sqrt r\,(2\sin(h/2)/h)|\theta|\) and \(2|\theta|\).
On this arc \(|H_1|=\log(1/|\theta|)+O(1)\),
and \(|e^{\lambda(1-z)}|^2\le e^{4\lambda h}\).
Integration gives the two leading coefficients in (11) up to
factors tending to 1 as \(h\downarrow0\).
The arc \(|\theta|<\delta\) contributes
\(O(\log(1/\delta))\) to the \(L_0\) integral and
\(O(1/\log(1/\delta))\) to the \(R_\lambda\) integral.
The complement of \(|\theta|\le h\) contributes \(O_{\lambda,h}(1)\).
This proves (11). Taking \(r=1-1/(n\log(n+1))\), the first \(n\)
Taylor coefficient squares are bounded by a factor \(1+o(1)\)
times the squared radial norms. It follows that
\[
 \limsup_{t\to\infty}\frac{V_t(L_0)}{\log^2(t+1)}
       \le\frac1{2\pi},\qquad
 \limsup_{N\to\infty}\frac{B_N(R_\lambda)}{\log\log N}
       \le\frac1{\pi}.
\]
To control the finitely many early \(t\), modify \(L_0\) to
\(L_\lambda=L_0e^{-\lambda(1-z)}\). The two factors still
multiply to \((1-z)^{-1}\).
Multiplication by \(e^{-\lambda(1-z)}\) averages delayed copies
of the coefficient sequence with the Poisson probabilities
\(e^{-\lambda}\lambda^j/j!\).
By the triangle inequality it cannot increase the norm of any
initial coefficient segment. Every fixed initial segment tends
to zero as \(\lambda\to\infty\).
Hence for any \(\epsilon>0\) one fixed \(\lambda\) gives
\(\sup_t\sqrt{V_t(L_\lambda)}/\log(t+1)\le(2\pi)^{-1/2}+\epsilon\).
Its \(R_\lambda\) bound proves the desired limsup on \(K_N^2\)
upon sending \(\epsilon\) to zero.
\end{proof}

\section{Time-dependent factors retain the leading constant}

The next result uses the hybrid scheme of Chan, Shi, and Song
\cite{CSS} with a decaying privacy allocation between its two
components. The allocation controls the marginal errors from
completed epochs and lets the mechanism devote a fraction
tending to one of each event's privacy budget to its own epoch.
The leading coefficient alone also follows from a one-level hybrid.
For example, reserving a fraction \(\Theta((k+1)^{-1/2})\) of the
budget for an independent Gaussian estimate of the \(k\)-th epoch total
makes the coarse variance and the additional fine variance both
\(O(k^{3/2})\) in normalized units. The nested coarse mechanism
below improves the resulting additive error term.

\begin{theorem}\label{thm:general}
For each \(\rho>0\), a causal additive Gaussian prefix mechanism
whose horizon need not be specified has event-level \(\rho\)-zCDP
on every finite transcript. Its marginal standard deviation at any
deterministic time \(t\), multiplied by \(\sqrt{2\rho}\), is at most
\[
 \frac{\log t}{\pi}+O\bigl(\log(2+\log t)\bigr).
 \tag{12}
\]
The leading constant in the limsup of the normalized standard
deviation divided by \(\log(t+1)\) is optimal among centered
additive Gaussian mechanisms with fixed covariance.
\end{theorem}

\begin{proof}
The square-root factorization \(P_n=C_n^2\) uses the coefficients
\(\binom{2j}{j}/4^j\) of \((1-z)^{-1/2}\) on lag \(j\).
Their squared sum for \(j<n\) is \(\pi^{-1}\log n+O(1)\)
by Stirling's estimate. At budget \(\rho a\), the finite block
mechanism for \(n\) events therefore has per-release variance
multiplied by \(2\rho\) at most
\(a^{-1}(\pi^{-1}\log n+C)^2\), for an absolute \(C\).
To implement it causally, sample the additive noise
\(C_n g\) before the block, where \(g\) is isotropic Gaussian with
variance calibrated to the squared maximum column norm of \(C_n\).
The released vector is a post-processing of the private strategy
\(C_nx+g\) and each release combines the presampled noise with the
true prefix of the block.

Fine epoch \(E_k=[2^k,2^{k+1}-1]\) has length \(2^k\), for
\(k\ge0\). The completed epoch sums \(y_i=\sum_{s\in E_{i-1}}x_s\)
form a second stream, indexed by \(i\ge1\). Set
\[
 \eta_i=\frac{\log(i+2)}{4(i+1)}.
\]
This decreases in \(i\) and is at most \(1/2\). Use a fresh square-root
mechanism in \(E_k\) at budget \(\rho(1-\eta_{k+1})\).
For the coarse stream \(y_i\), divide the indices into dyadic
groups \(G_j=[2^j,2^{j+1}-1]\) with endpoint \(b_j=2^{j+1}-1\).
For each group release its local coarse prefixes by a square-root
mechanism at budget \(\rho\eta_{b_j}/2\), and release an
independently noised group total at the same budget.
The query at time \(t\in E_k\) uses the fine local prefix estimate
and the coarse estimate of \(\sum_{i=1}^k y_i\). The latter
sums the current coarse group prefix and all previously finished
coarse group totals. All random sources in these components are
independent.

An event in \(E_k\) affects one fine mechanism and changes \(y_{k+1}\)
by at most one. Its coarse budget in the group \(G_j\) containing
\(k+1\) is at most \(\rho\eta_{b_j}\le\rho\eta_{k+1}\).
Parallel composition across groups, addition of the two budgets
for the affected event, and post-processing prove the privacy
claim. The argument applies to any deterministically truncated
transcript. A stopping rule adapted to the public releases is
also allowed by post-processing.

For a coarse prefix at index \(i\in G_j\), normalized variance is
at most
\[
 \frac{2}{\eta_{b_j}}\bigl((\pi^{-1}j\log2+C)^2+j\bigr)
       =O((i+1)\log(i+2)).
\]
The \(j\) completed groups each contribute at most
\(2/\eta_{b_j}\), since their endpoints precede \(b_j\).
At \(t\in E_k\), normalized fine variance is at most
\[
 \frac{(\pi^{-1}k\log2+C)^2}{1-\eta_{k+1}}
   \le (\pi^{-1}k\log2)^2+O((k+1)\log(k+2)).
\]
The total variance is the sum of these two independent variances.
Taking square roots and using \(k\log2\le\log t\) gives (12).

For the lower bound, on each finite horizon \(n\), let \(\Sigma\)
be the covariance of any centered additive Gaussian mechanism.
Finite \(\rho\) and invertibility of \(P_n\) force \(\Sigma\) to be
positive definite. The Gaussian privacy condition requires
\(\max_j\nnorm{\Sigma^{-1/2}P_ne_j}_2\le\sqrt{2\rho}\).
Factorizing \(P_n=\Sigma^{1/2}(\Sigma^{-1/2}P_n)\) shows that
the maximum normalized marginal standard deviation through \(n\)
is at least \(\gamma_2(P_n)\). Lemma~\ref{lem:prefix} gives
\(\limsup_{t\to\infty}\sqrt{2\rho\,\operatorname{Var}(Z_t)}/
\log(t+1)\ge1/\pi\), as any eventual smaller coefficient would
give a smaller maximum through all sufficiently large \(n\).
\end{proof}

The construction works with unknown duration and uses time-dependent
coefficients. If only smoothness of the marginal variance is wanted,
one can add independent output noise to reach a deterministic smooth
upper envelope of the form in (12). This post-processing preserves
the leading constant and privacy. Theorem~\ref{thm:sum} concerns
the Toeplitz restriction itself, which imposes a common coefficient
sequence on all releases.

\section*{AI disclosure}

An OpenAI Codex research subagent selected the problem and generated the initial
theorem statements, proofs, algorithm, manuscript text, and Python verification
code. The main Codex agent searched for related work, rederived the main
arguments, ran computational checks, and revised the manuscript. No human proof
check has been reported for this version.


\begin{thebibliography}{9}
\bibitem{AY}
J. D. Andersson and A. Yehudayoff.
On the space complexity of online convolution.
\href{https://arxiv.org/abs/2505.00181}{arXiv:2505.00181}.

\bibitem{BS}
M. Bun and T. Steinke.
Concentrated differential privacy: Simplifications, extensions,
and lower bounds. TCC 2016-B.
\href{https://arxiv.org/abs/1605.02065}{arXiv:1605.02065}.

\bibitem{CSS}
T.-H. H. Chan, E. Shi, and D. Song.
Private and continual release of statistics.
\emph{ACM Transactions on Information and System Security}
14(3), 2011.
\href{https://doi.org/10.1145/2043621.2043626}{DOI}.

\bibitem{FHU}
H. Fichtenberger, M. Henzinger, and J. Upadhyay.
Constant matters: Fine-grained error bound on differentially private
continual observation. ICML 2023.
\href{https://proceedings.mlr.press/v202/fichtenberger23a.html}{PMLR}.

\bibitem{HUU}
M. Henzinger, J. Upadhyay, and S. Upadhyay.
Almost tight error bounds on differentially private continual counting.
SODA 2023.
\href{https://doi.org/10.1137/1.9781611977554.ch183}{DOI}.

\bibitem{JF}
B. Jacobsen and K. Fawaz.
Private continual counting of unbounded streams. NeurIPS 2025.
Corrected version, 8 November 2026.
\href{https://arxiv.org/html/2506.15018v3}{arXiv:2506.15018v3}.
\end{thebibliography}
\end{document}